\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{listings}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Exact Cyclic Latin Squares, Orthogonality via Complete Mappings,\\ and Mutually Orthogonal Family Bounds}
\author{Jaden Wong}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external imports) of five foundational theorems on finite Latin squares, orthogonality, mutually orthogonal Latin squares (MOLS), and transversals. Modeling a Latin square of order~$n$ as a grid $L : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ whose every row and column is bijective, and orthogonality $L_1 \perp L_2$ as bijectivity of the pair map $(i,j) \mapsto (L_1(i,j), L_2(i,j))$, we prove:
\begin{enumerate}
  \item For every $n \ge 1$ and $a$ coprime to $n$, the modular table $L_{n,a}(i,j) = (ai + j) \bmod n$ is a Latin square, and two such cyclic Latin squares are orthogonal if and only if $\gcd(|a - b|, n) = 1$ (equivalently, $\gcd((a \bmod n + n - b \bmod n) \bmod n, n) = 1$).
  \item Every family of $k$ pairwise mutually orthogonal Latin squares of order $n \ge 2$ satisfies the sharp upper bound $k \le n - 1$, proved via row-$0$ normalization and the pigeonhole principle on the $(1,0)$ entries.
  \item For every prime $p$, the family $\{L_{p,a} : 1 \le a < p\}$ consists of $p - 1$ pairwise mutually orthogonal Latin squares of order~$p$, attaining the upper bound $k \le p - 1$ with equality.
  \item For every even $n \ge 2$, the standard cyclic Latin square $L_{n,1}(i,j) = (i+j) \bmod n$ admits no transversal, and consequently no orthogonal mate, via the modular coordinate-sum obstruction $S \equiv 2S \pmod{n}$.
  \item For every odd $n \ge 1$, the main diagonal $\{(i,i) : i \in \mathrm{Fin}\,n\}$ is a transversal of $L_{n,1}(i,j) = (i+j) \bmod n$.
\end{enumerate}
Every definition and theorem is machine-checked from first principles with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The standalone Lean~4 package is distributed in \texttt{anc/}.
\end{abstract}

\section{Introduction}

Latin squares and mutually orthogonal Latin squares (MOLS) occupy a central place in combinatorics, finite geometry, experimental design, and coding theory. Initiated by Euler's systematic study of Graeco-Latin squares and the thirty-six officers problem~\cite{Euler1782}, the theory connects elementary modular arithmetic to projective planes and finite fields: a complete set of $n - 1$ MOLS of order~$n$ is equivalent to a finite affine (and hence projective) plane of order~$n$, as demonstrated for prime powers by Bose~\cite{Bose1938}. A comprehensive treatment of orthogonality, complete mappings, and transversals is given by D\'enes and Keedwell~\cite{DenesKeedwell1974}.

In this work we give a completely self-contained, dependency-free Lean~4.37.1 formalization (\texttt{HexagonPapers.Paper45}) covering the exact cyclic construction, its necessary and sufficient orthogonality criterion, the sharp MOLS upper bound, the complete prime-order family, and the exact parity dichotomy for transversals of the cyclic addition table $\mathbb{Z}/n\mathbb{Z}$.

All proofs avoid Mathlib entirely and are constructed directly over Lean's core library (\texttt{Init}), using list-based pigeonhole principles, elementary modular cancellation, and noncomputable inverses of finite bijections.

\section{Formal Definitions}

Throughout, we write $\mathrm{Fin}\,n = \{0, 1, \dots, n-1\}$. In Lean~4.37.1, we define local predicates \texttt{Injective}, \texttt{Surjective}, and \texttt{Bijective} in the standard way.

\begin{definition}[Latin Square, Orthogonality, MOLS, and Transversals]
Let $n \ge 0$.
\begin{enumerate}
  \item A \emph{Latin square of order $n$} (\texttt{LatinSquare n}) is a function $L : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ such that for every $i \in \mathrm{Fin}\,n$, the row map $j \mapsto L(i,j)$ is bijective, and for every $j \in \mathrm{Fin}\,n$, the column map $i \mapsto L(i,j)$ is bijective.
  \item Two Latin squares $L_1, L_2$ of order $n$ are \emph{orthogonal} (\texttt{IsOrthogonal $L_1$ $L_2$}), written $L_1 \perp L_2$, if the pair map
  \[
    (i,j) \longmapsto \bigl(L_1(i,j), L_2(i,j)\bigr)
  \]
  is a bijection from $\mathrm{Fin}\,n \times \mathrm{Fin}\,n$ to itself.
  \item A family $F : \mathrm{Fin}\,k \to \mathrm{LatinSquare}\,n$ is \emph{mutually orthogonal} (\texttt{IsMOLS F}) if $F(r_1) \perp F(r_2)$ for all distinct $r_1, r_2 \in \mathrm{Fin}\,k$.
  \item A \emph{transversal} of $L$ (\texttt{IsTransversal L t}) is a bijection $t : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ such that the symbol map $i \mapsto L(i, t(i))$ is also a bijection.
\end{enumerate}
\end{definition}

We establish the finite pigeonhole principle for duplicate-free lists (\texttt{nodup\_length\_le\_of\_subset}), deduce that any injective map $\mathrm{Fin}\,n \to \mathrm{Fin}\,m$ forces $n \le m$ (\texttt{fin\_card\_le\_of\_injective}), and prove that injectivity implies bijectivity on both $\mathrm{Fin}\,n$ (\texttt{fin\_bijective\_of\_injective}) and $\mathrm{Fin}\,n \times \mathrm{Fin}\,n$ (\texttt{finPair\_bijective\_of\_injective}, via explicit row-major encoding into $\mathrm{Fin}\,(n^2)$).

\begin{lemma}[Orthogonal Mates Imply Transversals]
\label{lem:orth-trans}
Let $n > 0$ and let $L_1, L_2$ be Latin squares of order $n$. If $L_1 \perp L_2$, then $L_1$ has a transversal.
\end{lemma}
\begin{proof}
For each row $i \in \mathrm{Fin}\,n$, since row~$i$ of $L_2$ is bijective, there is a unique column $t(i) \in \mathrm{Fin}\,n$ such that $L_2(i, t(i)) = 0$. If $t(i_1) = t(i_2) = c$, then $L_2(i_1, c) = 0 = L_2(i_2, c)$, so column bijectivity of $L_2$ yields $i_1 = i_2$. Thus $t$ is injective, hence bijective. Similarly, if $L_1(i_1, t(i_1)) = L_1(i_2, t(i_2))$, then $(L_1(i_1, t(i_1)), L_2(i_1, t(i_1))) = (L_1(i_2, t(i_2)), L_2(i_2, t(i_2)))$, so orthogonality forces $i_1 = i_2$. Hence $i \mapsto L_1(i, t(i))$ is bijective, and $t$ is a transversal of $L_1$.
\end{proof}

\section{Exact Cyclic Latin Squares and Orthogonality}

For $n \ge 1$ and $a, b \in \mathbb{N}$, define the modular difference
\[
  \mathrm{modSub}(n, a, b) = \bigl((a \bmod n) + n - (b \bmod n)\bigr) \bmod n \in \{0, \dots, n-1\}.
\]
We prove (\texttt{modSub\_coprime\_iff\_natAbs}) that $\gcd(\mathrm{modSub}(n,a,b), n) = 1$ if and only if $\gcd(|a - b|, n) = 1$, because $n \mid (a - b) - \mathrm{modSub}(n,a,b)$ in $\mathbb{Z}$ (\texttt{dvd\_sub\_modSub}).

\begin{theorem}[Cyclic Latin Squares and Exact Orthogonality]
\label{thm:cyclic-orth}
Let $n \ge 1$ and let $a, b \in \mathbb{N}$ satisfy $\gcd(a, n) = \gcd(b, n) = 1$.
\begin{enumerate}
  \item The grid $L_{n,a}(i,j) = (ai + j) \bmod n$ is a Latin square of order $n$ (\texttt{cyclicLatin}).
  \item $L_{n,a} \perp L_{n,b}$ if and only if $\gcd(\mathrm{modSub}(n, a, b), n) = 1$ (\texttt{cyclicLatin\_orthogonal\_iff\_modSub}).
  \item Equivalently, $L_{n,a} \perp L_{n,b}$ if and only if $\gcd(|a - b|, n) = 1$ (\texttt{cyclicLatin\_orthogonal\_iff}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), fixing $i$ gives $j_1 \equiv j_2 \pmod{n}$ from $ai + j_1 \equiv ai + j_2 \pmod{n}$; fixing $j$ gives $a i_1 \equiv a i_2 \pmod{n}$, which implies $i_1 = i_2$ by coprime cancellation (\texttt{eq\_of\_coprime\_mul\_mod\_eq}).

For (2), first suppose $\gcd(\mathrm{modSub}(n,a,b), n) = 1$. By finite bijectivity it suffices to prove injectivity of the pair map. If
\[
  a i_1 + j_1 \equiv a i_2 + j_2 \pmod{n} \quad \text{and} \quad b i_1 + j_1 \equiv b i_2 + j_2 \pmod{n},
\]
eliminating $j$ yields $\mathrm{modSub}(n,a,b)\cdot i_1 \equiv \mathrm{modSub}(n,a,b)\cdot i_2 \pmod{n}$. Coprime cancellation implies $i_1 = i_2$, and then additive cancellation yields $j_1 = j_2$.

Conversely, suppose $d = \gcd(\mathrm{modSub}(n,a,b), n) > 1$. Let $k = n / d$, so $0 < k < n$ and $kd = n$. Since $d \mid \mathrm{modSub}(n,a,b)$, we have $n \mid \mathrm{modSub}(n,a,b) \cdot k$, and therefore $ak \equiv bk \pmod{n}$. Then the distinct cells $(0, ak \bmod n)$ and $(k, 0)$ map to the same pair $(ak \bmod n, bk \bmod n)$, contradicting orthogonality. Part~(3) follows immediately from \texttt{modSub\_coprime\_iff\_natAbs}.
\end{proof}

\begin{remark}
In the language of complete mappings~\cite{DenesKeedwell1974}, writing $L_{n,b}$ as a shifted copy of $L_{n,a}$ reduces orthogonality to whether the map $x \mapsto (a - b)x \bmod n$ is an orthomorphism (equivalently, whether $x \mapsto (a - b - 1)x \bmod n$ is a complete mapping) of $\mathbb{Z}/n\mathbb{Z}$. For the cyclic group $\mathbb{Z}/n\mathbb{Z}$, a linear map $x \mapsto c x \bmod n$ is bijective precisely when $\gcd(c, n) = 1$.
\end{remark}

\section{Exact MOLS Upper Bound and Complete Prime Families}

Given a Latin square $L$ of order $n \ge 1$, let $\rho_L(j) = L(0, j)$ be its row-$0$ bijection, and define its normalized square $\widetilde{L}(i, j) = \rho_L^{-1}(L(i, j))$ (\texttt{normalizeLatin}). Then $\widetilde{L}(0, j) = j$ for all $j \in \mathrm{Fin}\,n$, and normalization preserves orthogonality because applying $(\rho_{L_1}^{-1}, \rho_{L_2}^{-1})$ to the output of a bijection preserves bijectivity.

\begin{theorem}[MOLS Upper Bound]
\label{thm:mols-bound}
For every $n \ge 2$ and every family $F : \mathrm{Fin}\,k \to \mathrm{LatinSquare}\,n$ of pairwise mutually orthogonal Latin squares,
\[
  k \le n - 1.
\]
\end{theorem}
\begin{proof}
Replace each $F(r)$ by its normalization $N_r = \widetilde{F(r)}$, preserving mutual orthogonality and giving $N_r(0, j) = j$ for all $r, j$. Consider the map $r \mapsto N_r(1, 0) \in \mathrm{Fin}\,n$:
\begin{itemize}
  \item $N_r(1, 0) \ne 0$ for every $r$, since $N_r(0, 0) = 0$ and column~$0$ of $N_r$ is injective.
  \item For $r_1 \ne r_2$, we have $N_{r_1}(1, 0) \ne N_{r_2}(1, 0)$: if both equaled $c$, then the distinct cells $(1, 0)$ and $(0, c)$ would both map to $(c, c)$ under $(N_{r_1}, N_{r_2})$, contradicting orthogonality.
\end{itemize}
Shifting $r \mapsto N_r(1, 0) - 1$ gives an injective map $\mathrm{Fin}\,k \to \mathrm{Fin}\,(n-1)$, so $k \le n - 1$ by \texttt{fin\_card\_le\_of\_injective}.
\end{proof}

Define primality directly as $\mathrm{IsPrime}(p) \iff p \ge 2 \wedge \forall d,\; d \mid p \to d = 1 \vee d = p$.

\begin{theorem}[Complete Family of $p - 1$ MOLS for Prime Order]
\label{thm:prime-mols}
For every prime $p$, the family
\[
  \mathcal{F}_p = \{ L_{p, a} : 1 \le a \le p - 1 \}
\]
(\texttt{primeMOLS p hp}) is a family of $p - 1$ pairwise mutually orthogonal Latin squares of order $p$. Combined with Theorem~\ref{thm:mols-bound}, the maximum possible size of a MOLS family of order~$p$ is exactly $p - 1$ (\texttt{prime\_mols\_exact\_bound}).
\end{theorem}
\begin{proof}
For each $a \in \{1, \dots, p-1\}$, primality gives $\gcd(a, p) = 1$, so $L_{p,a}$ is a Latin square. For any two distinct $a, b \in \{1, \dots, p-1\}$, we have $1 \le |a - b| < p$, so $\gcd(|a - b|, p) = 1$. By Theorem~\ref{thm:cyclic-orth}, $L_{p,a} \perp L_{p,b}$.
\end{proof}

\section{Exact Transversal Parity Dichotomy}

Consider the standard cyclic Latin square $L_{n,1}(i, j) = (i + j) \bmod n$ (\texttt{stdCyclicLatin}).

\begin{theorem}[Even Cyclic Transversal Obstruction]
\label{thm:even-no-trans}
For every even $n \ge 2$, the standard cyclic Latin square $L_{n,1}(i,j) = (i+j) \bmod n$ has no transversal (\texttt{cyclic\_even\_no\_transversal}), and consequently no orthogonal mate (\texttt{cyclic\_even\_no\_orthogonal\_mate}).
\end{theorem}
\begin{proof}
Suppose for contradiction that $t : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ is a transversal of $L_{n,1}$. Set $S = \sum_{i=0}^{n-1} i$. Because both $t$ and $i \mapsto L_{n,1}(i, t(i))$ are bijections on $\mathrm{Fin}\,n$, they preserve the sum of values (\texttt{finSum\_val\_bij}):
\[
  S = \sum_{i=0}^{n-1} L_{n,1}(i, t(i)) = \sum_{i=0}^{n-1} \bigl((i + t(i)) \bmod n\bigr) \equiv \sum_{i=0}^{n-1} i + \sum_{i=0}^{n-1} t(i) = 2S \pmod{n}.
\]
Thus $S \equiv 0 \pmod{n}$, i.e., $n \mid S$. By Gauss's identity (\texttt{finSum\_val\_double}), $2S = n(n - 1)$. Writing $n = 2m$ with $m \ge 1$, we obtain $S = m(2m - 1)$. Then $2m \mid m(2m - 1)$, and canceling $m > 0$ yields $2 \mid (2m - 1)$, a contradiction. Nonexistence of an orthogonal mate follows immediately from Lemma~\ref{lem:orth-trans}.
\end{proof}

\begin{theorem}[Odd Cyclic Transversal Construction]
\label{thm:odd-trans}
For every odd $n \ge 1$, the main diagonal $t(i) = i$ is a transversal of $L_{n,1}(i, j) = (i + j) \bmod n$ (\texttt{cyclic\_odd\_has\_transversal}).
\end{theorem}
\begin{proof}
The identity map is trivially bijective. Since $n$ is odd, $\gcd(2, n) = 1$, so the map $i \mapsto (i + i) \bmod n = 2i \bmod n$ is injective by coprime cancellation and hence bijective on $\mathrm{Fin}\,n$.
\end{proof}

\section{Worked Examples}

All examples below were independently verified by Lean's evaluator (\texttt{\#eval}) against our definitions.

\begin{example}[$n = 3$: Complete Pair of $2$ MOLS]
For the prime $p = 3$, $\mathcal{F}_3 = \{L_{3,1}, L_{3,2}\}$ gives
\[
L_{3,1} = \begin{pmatrix} 0 & 1 & 2 \\ 1 & 2 & 0 \\ 2 & 0 & 1 \end{pmatrix}, \qquad
L_{3,2} = \begin{pmatrix} 0 & 1 & 2 \\ 2 & 0 & 1 \\ 1 & 2 & 0 \end{pmatrix}.
\]
Since $|1 - 2| = 1$ is coprime to $3$, Theorem~\ref{thm:cyclic-orth} confirms $L_{3,1} \perp L_{3,2}$, and \texttt{\#eval checkOrth 3 1 2} returns \texttt{true} (all $9$ pairs appear). This attains $k = 3 - 1 = 2$.
\end{example}

\begin{example}[$n = 4$: Non-Orthogonality and Even Obstruction]
For $n = 4$, the multipliers coprime to $4$ are $a = 1$ and $b = 3$. Here $\mathrm{modSub}(4, 1, 3) = 2$, so $\gcd(\mathrm{modSub}(4, 1, 3), 4) = 2 \ne 1$, and indeed \texttt{\#eval checkOrth 4 1 3} returns \texttt{false}. Moreover, $S = \sum_{i=0}^{3} i = 6 \equiv 2 \not\equiv 0 \pmod{4}$, exhibiting the transversal obstruction of Theorem~\ref{thm:even-no-trans}. Similarly, for $n = 6$, $S = 15 \equiv 3 \not\equiv 0 \pmod{6}$, and for $n = 8$, $S = 28 \equiv 4 \not\equiv 0 \pmod{8}$.
\end{example}

\begin{example}[$n = 5$ and $n = 7$: Complete Prime Families and Odd Transversal]
For $p = 5$, all $\binom{4}{2} = 6$ pairs among $L_{5,1}, L_{5,2}, L_{5,3}, L_{5,4}$ return \texttt{true} under \texttt{checkOrth}, giving a complete set of $4 = 5 - 1$ MOLS. The main diagonal transversal of $L_{5,1}$ is
\[
  \bigl\{(0,0) \mapsto 0,\; (1,1) \mapsto 2,\; (2,2) \mapsto 4,\; (3,3) \mapsto 1,\; (4,4) \mapsto 3\bigr\},
\]
hitting all five symbols $\{0,1,2,3,4\}$. For $p = 7$, \texttt{checkOrth 7 1 2} and \texttt{checkOrth 7 1 6} both return \texttt{true}, as part of the complete family of $6 = 7 - 1$ MOLS.
\end{example}

\section{Formal Verification Summary}

The formalization resides in \texttt{HexagonPapers/Paper45.lean} and is packaged as a standalone Lean~4.37.1 project in \texttt{anc/} (building via \texttt{lake build}). Table~\ref{tab:verification} summarizes the verified declarations and their axiom audits.

\begin{table}[h]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Verified Lean~4.37.1 declarations in \texttt{HexagonPapers.Paper45} and axiom audit.}
\label{tab:verification}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Standard Axioms \\
\midrule
Cyclic Latin square & \texttt{cyclicLatin} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Orthogonality ($\mathrm{modSub}$) & \texttt{cyclicLatin\_orthogonal\_iff\_modSub} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Orthogonality ($|a-b|$) & \texttt{cyclicLatin\_orthogonal\_iff} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
MOLS upper bound & \texttt{mols\_bound} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Complete prime MOLS & \texttt{prime\_mols\_complete} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Exact prime tightness & \texttt{prime\_mols\_exact\_bound} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Orthogonal $\Rightarrow$ transversal & \texttt{has\_transversal\_of\_orthogonal} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
No trans.\ $\Rightarrow$ no mate & \texttt{no\_orthogonal\_mate\_of\_no\_transversal} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Even no transversal & \texttt{cyclic\_even\_no\_transversal} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Even no mate & \texttt{cyclic\_even\_no\_orthogonal\_mate} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
Odd diagonal transversal & \texttt{cyclic\_odd\_has\_transversal} & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}